\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[left=24mm,right=24mm,top=25mm,bottom=23mm,headheight=23pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{amsmath,amsthm,graphicx,xcolor,fancyhdr,titlesec}
\usepackage{newtxtext,newtxmath}
\definecolor{ink}{HTML}{132D44}
\definecolor{sea}{HTML}{076D6B}
\definecolor{mute}{HTML}{465D71}
\definecolor{pale}{HTML}{ECF5F4}
\usepackage[unicode,colorlinks=true,allcolors=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Maximum one-row extensions of Latin rectangles: the two-exception conjecture of McKay and Wanless},pdfauthor={Mingzhe Sheng},bookmarksnumbered=false,hypertexnames=false}
\renewcommand{\headrule}{\hbox to\headwidth{\color{sea}\leaders\hrule height 0.6pt\hfill}}
\titleformat{\section}{\large\bfseries\color{ink}}{\textcolor{sea}{\thesection}}{.7em}{}
\titlespacing*{\section}{0pt}{7pt}{8pt}
\newcommand{\lead}[1]{\par\textbf{\color{sea}#1}\enspace}

\newcommand{\refentry}[2]{\par\hangindent=5.1em\hangafter=1\makebox[5.1em][l]{\bfseries\color{sea}#1}#2\par}

\usepackage{microtype,booktabs,tabularx}
\begin{document}
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt}
{\color{ink}\bfseries\fontsize{21}{25}\selectfont Maximum one-row extensions of Latin rectangles\par}
{\large\color{sea}The two-exception conjecture of McKay and Wanless\par}
\medskip
{\large\bfseries Mingzhe Sheng\par}
{\small\color{mute}20 December 2026 \enspace$\cdot$\enspace Primarily AI-generated preprint\par}
\medskip
\lead{Abstract.} Let $n=mk$ with $m\ge2$. How many ways can one add a row to a $k\times n$ Latin rectangle? We give a computer-assisted proof of the two-exception conjecture of McKay and Wanless. Except for $(m,k)=(3,2)$ and $(3,3)$, the number of extensions is maximized precisely when the graph of used column-symbol pairs is a disjoint union of $m$ copies of $K_{k,k}$. For $m=3$ with $k\ge5$ and $m=4$ with $k\ge2$, every other graph loses more than $1/(300k^2)$ of the maximum. We bound the changes in all power sums of the rook polynomial zeros by the four-cycle deficit. Positive rational quadrature and a search at small deficits cover the finite ranges. Uniform integral estimates cover the remaining degrees. The classification uses earlier results of McKay and Wanless, including their published enumeration for $k=4$ and $n=12$.

{\small\color{mute}\textbf{Provenance.} The submitting contributor directed the project and requested successive rounds of review and revision. OpenAI Codex agents developed the arguments, wrote the manuscript and carried out internal reviews. Python programs verify the arithmetic certificates and finite searches. No formal verification or external peer review is claimed.\par}
\medskip
\section{Statement and scope}

A $k\times n$ Latin rectangle has $n$ symbols and is to be extended by a single row. Its used column--symbol pairs form a simple $k$-regular bipartite graph $G$, with $n$ vertices in each part. Every such graph occurs by bipartite edge colouring. Write $E(G)$ for the number of perfect matchings of the bipartite complement. This is exactly the number of extensions. Suppose $n=mk$, with integers $m\ge2$ and $k\ge1$. Write $S=mK_{k,k}$.

\textbf{Theorem.} Except when $(m,k)=(3,2)$ or $(3,3)$, the unique maximizing used-pair graph is $S$, up to independent relabelling of the two parts. In the two exceptions $S$ is strictly suboptimal. Moreover, for $G\not\simeq S$,
\[
 E(S)-E(G)>\frac{E(S)}{300k^2}
 \qquad \text{if }(m=3,\ k\ge5)\ \text{or }(m=4,\ k\ge2). \tag{1}
\]
The uniqueness assertion concerns the graph, irrespective of its decomposition into labelled rows. 

\textbf{External finite input.} For the $4\times12$ case $(m,k)=(3,4)$, uniqueness is taken from the published MW enumeration below. The local program checks the value at $3K_{4,4}$ only. Inequality (1) does not use this enumeration.

This is the stronger of the two statements discussed at the end of \href{https://www.combinatorics.org/ojs/index.php/eljc/article/download/v5i1r11/pdf/\#page=19}{McKay and Wanless (1998), p. 19}, abbreviated MW. We use their paper as follows.

\par\noindent\textcolor{sea}{\textbullet}\enspace For $m=2$ apply \href{https://www.combinatorics.org/ojs/index.php/eljc/article/download/v5i1r11/pdf/\#page=3}{Corollary 1, p. 3}. A disconnected graph here must be two complete components. For $m\ge5$ and $k\ge2$ apply \href{https://www.combinatorics.org/ojs/index.php/eljc/article/download/v5i1r11/pdf/\#page=18}{Theorem 10, p. 18}. For $k=2$ use \href{https://www.combinatorics.org/ojs/index.php/eljc/article/download/v5i1r11/pdf/\#page=4}{Theorem 4, p. 4}. At even $n\ge8$ maximizing the component count forces all components to be four-cycles. The $k=1$ case is immediate.
\par\noindent\textcolor{sea}{\textbullet}\enspace \href{https://www.combinatorics.org/ojs/index.php/eljc/article/download/v5i1r11/pdf/\#page=6}{MW \S{}4, p. 6} gives Conjecture 1 and explicit counterexamples with counts $82>80$ and $12108>12096$ for the two exceptional pairs, respectively.
\par\noindent\textcolor{sea}{\textbullet}\enspace We use the published enumeration for $(m,k)=(3,4)$. \href{https://www.combinatorics.org/ojs/index.php/eljc/article/download/v5i1r11/pdf/\#page=7}{The paragraph before the research problem on p. 7} explicitly confirms Conjecture 1 for this pair. \href{https://www.combinatorics.org/ojs/index.php/eljc/article/download/v5i1r11/pdf/\#page=8}{Table 1 on p. 8}, at \textbf{row $n=12$, column $k=4$}, gives $3J_4$ with $4\,783\,104$ extensions. The \href{https://www.combinatorics.org/ojs/index.php/eljc/article/download/v5i1r11/pdf/\#page=9}{notes on p. 9} explain that provisional cases have an asterisk. The entry used here has none. We did not rerun the full enumeration. We use no provisional entries.

This reduces the qualitative statement to (1). Our proof of (1) includes $(4,3)$ independently.

\begin{center}\small\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\linewidth}{@{}cc>{\raggedright\arraybackslash}X@{}}\toprule
{\bfseries $m$} & {\bfseries $k$} & {\bfseries Method}\\\midrule
3 & 5--10 & Positive quadrature above the thresholds in \S{}5, Appendix~A below them\\
3 & 11--75 & Positive quadrature\\
3 & $\ge76$ & Uniform interval bounds\\
4 & 2 & Cycle decomposition in \S{}2\\
4 & 3--29 & Positive quadrature\\
4 & $\ge30$ & Uniform interval bounds\\\bottomrule
\end{tabularx}\end{center}

\textbf{Related work.} \href{https://hexagonmath.org/pdf/2611.01332v1}{Wang and Zhu, Theorem 1 and \S\S{}2--5} already combine a census at small four-cycle counts, moments of rook-polynomial zeros and exact Laguerre quadrature in the $(13,9,6)$ design minimization problem. Here the comparison is at the maximum, near a union of complete blocks. We need control at every moment order in terms of the loss of four-cycles, discrete sign constraints and a certified cover of both the finite and infinite parameter ranges.

The estimates use two facts together. The first is a two-sided bound on changes of matching-root power sums, with the same four-cycle deficit in every degree. The second is that a positive value of a monic real-rooted polynomial below its largest root needs at least \textbf{two} roots above the argument. We impose this discrete constraint on logarithmic majorants. For small parameters we integrate using specially chosen \textbf{positive} rational quadrature rules. In this way a poor bound in a short interval need not enter the comparison at all.

\section{Rook polynomials and the four-cycle deficit}

Write $M_j(G)$ for the number of $j$-edge matchings and
\[
 R_G(x)=\sum_{j=0}^n(-1)^jM_j(G)x^{n-j},\qquad
 E(G)=\int_0^\infty e^{-x}R_G(x)\,dx. \tag{2}
\]
The integral follows by inclusion-exclusion. Put $h=k-1$ and $b=4h$. First dispose of $m=4,k=2$. The components are even cycles with half-lengths forming a partition of 8 into parts at least two. A cycle of length $2t$ has $\frac{2t}{2t-j}\binom{2t-j}j$ matchings of size $j$, by splitting according to the presence of a distinguished edge. Multiplication over components and (2) give the following counts.
\[
\begin{array}{c|rrrrrrr}
\text{parts}&2222&224&233&26&35&44&8\\ \hline
E&4752&4744&4740&4740&4738&4740&4738
\end{array}
\]
Thus the minimum positive relative loss is $8/4752>1/1200$. The program \texttt{small\_cases.py} also directly counts the avoiding permutations in the two counterexamples and checks the block value at $(3,4)$.

Henceforth $k\ge3$. The zeros of $R_G$ lie in $[0,b]$ by the matching polynomial theorem applied to $R_G(u^2)$, as in \href{https://www.combinatorics.org/ojs/index.php/eljc/article/download/v5i1r11/pdf/\#page=3}{MW Theorems 2 and 3, p. 3}. Write $s_j(G)$ for the power sums including multiplicities and $s_0(G)=n$. For $x$ strictly above the largest root,
\[
 R_G(x)=x^n\exp\left(-\sum_{j\ge1}\frac{s_j(G)}{j x^j}\right).
\]
We have $R_S=L_k^m$ with
\[
 L_k(x)=\sum_{j=0}^k(-1)^j\binom kj^2j!x^{k-j},\quad
 L_{i+1}=(x-2i-1)L_i-i^2 L_{i-1},\quad L_0=1,\quad L_1=x-1.
\]
The recurrence follows by coefficient comparison. Thus $L_k$ is the characteristic polynomial of the symmetric tridiagonal matrix with diagonal $1,3,\ldots,2k-1$ and off-diagonal $1,2,\ldots,k-1$. By the leading principal minor criterion, $x$ is above all roots of $R_S$ precisely when $L_i(x)>0$ for $1\le i\le k$.

Put $\Delta=C_4(S)-C_4(G)$, counting unoriented four-cycles. If $c_{ij}$ is the common-neighbour count for rows $i,j$, then
\[
 4\Delta=\sum_{i,j}c_{ij}(k-c_{ij}),\qquad
 2h^2\le\Delta\le nk h^2/4\quad(G\not\simeq S). \tag{3}
\]
Indeed $\sum_j c_{ij}=k^2$ and $C_4(G)=\sum_{i<j}\binom{c_{ij}}2$. This proves the identity and upper bound. We give details of the lower bound used in \href{https://www.combinatorics.org/ojs/index.php/eljc/article/download/v5i1r11/pdf/\#page=11}{MW Theorem 7, pp. 11--12}.

Discard complete components. At least $2k$ rows remain since their count is a multiple of $k$ and a component of size $k$ per side is complete. Group rows with equal neighbourhoods. For a row $i$ in a class of size $z\le k-1$, define $D_i=\tfrac12\sum_j c_{ij}(k-c_{ij})$. Its intersections outside this class are integers between $0$ and $h$ of sum $k(k-z)$. Concentrating this sum at $h$ with at most one partial term gives
\[
 D_i\ge (k-z)(k+z-1)/2 .
\]
If all classes have size at most $k-2$, the resulting bound $D_i\ge2k-3$ proves $\sum_i D_i\ge4h^2$. A class of $h$ rows has exactly one free neighbour slot at each of its $k$ columns. Its outside intersections, summing to $k$, contribute at least $2h$ to $\sum_j c_{ij}(k-c_{ij})$ for each of its rows. Including both orders in the sum of $D_i$, this accounts for at least $2h^2$. Two classes of size $h$ have disjoint column sets since $2h>k$, so their contributions can be added. Finally, if there is exactly one class of size $h$, the outside rows using its free slots must each have multiplicity one, and there are at least two such rows. Now
\[
 \sum_i D_i\ge h^2+2\cdot kh/2+(k-1)(2k-3)=4h^2.
\]
This proves (3).

\section{A power-sum comparison linear in the deficit}

All series inequalities in this section are coefficientwise. Put $C=1/(1-hzC)$ with constant term one and $H=1/(1-kzC)$. For $0\le d\le2k-1$ define
\[
 g_{2k-1}=1,\qquad
 g_d=\frac{1}{1-z(k-\lceil d/2\rceil)g_{d+1}}\quad (d<2k-1),
 \qquad A_r=\prod_{d=0}^{r-1}g_d.
\]
Then $s_j(S)=n[z^j]g_0$ and $s_j(G)\le n[z^j]H$.

For $r\ge4$ put
\[
 a_4=4,\qquad a_5=4h,\qquad
 a_{r+1}=(k-\lfloor r/2\rfloor)a_r\quad(5\le r<2k-1),
\]
\[
 d_r=4\sum_{s=1}^{\lfloor r/2\rfloor-1}s\,k^{2s-2}h^{r-2s-2}.
\]
Define $\ell_j,u_j$ by
\[
 \ell_j=[z^j]\sum_{r=4}^{2k-1}a_r z^r A_r^2 g_r,\qquad
 u_j=[z^j]\sum_{r=4}^{2k}d_r z^r A_r H C^r ,
 \tag{4}
\]
with the single replacement $\ell_5=u_5=40h$.

\textbf{Lemma 1.} For every $j$,
\[
 \Delta\ell_j\ \le\ s_j(G)-s_j(S)\ \le\ \Delta u_j. \tag{5}
\]
In particular the first three differences vanish and the next two are $4\Delta$ and $40h\Delta$.

\textbf{Proof.} For a simple oriented path $P$ in $G$, let $f_P$ be the generating function for closed walks at the root of its continuation tree, whose children append one unused neighbour. The variable $z$ counts pairs of steps. Thus
\[
 f_P=1/(1-z\sum_Q f_Q)
\]
where $Q$ runs over one-step continuations. The sum of $f_{(v)}$ over the $2n$ starting vertices, divided by two, has coefficients $s_j(G)$. To see this, let $\mu_F(u)$ be the monic matching polynomial of any graph $F$ with exponents $|V(F)|-2j$. The vertex-deletion recurrence shows that $u\mu_{F-v}(u)/\mu_F(u)$ obeys the same recursion at $z=u^{-2}$, with previous path vertices deleted. Sum and use $\sum_v\mu_{G-v}=\mu'_G$, $\mu_G(u)=R_G(u^2)$. The upper bounds $f_{(v)}\le H$ and $f_P\le C$ for longer paths follow from branching limits. At depth $d$ there are at least $k-\lceil d/2\rceil$ children up to depth $2k-1$, with equality for complete components. This gives $f_P\ge g_d$ there and the asserted identity for $S$.

For a path of $r$ \textbf{vertices}, write $e(P)$ for its number of children minus $k-\lfloor r/2\rfloor$. Equivalently it counts missing edges from its last vertex to earlier vertices in the opposite part. For $r<2k$,
\[
 f_P-g_{r-1}=z f_P g_{r-1}
 \left(\sum_Q(f_Q-g_r)+e(P)g_r\right).
\]
At $r=2k$ use $f_P-1=z f_P\sum_Q f_Q$ and the number of children is $e(P)$. Unrolling to this depth gives for each path $P$ of $r<2k$ vertices a contribution
\[
 \frac12 z^r A_r \left(\prod_{i=1}^r f_{P_i}\right)e(P)g_r ,
\]
where $P_i$ is its prefix of $i$ vertices. At $r=2k$ replace $e(P)g_r$ by $\sum_Q f_Q$. All contributions are nonnegative. The products in the display including $g_r$ and $A_r$ are bounded below by $A_r^2 g_r$ and above by $A_r H C^r$. The upper bound still works at $r=2k$ with the factor $e(P)$.

For the lower bound count just the missing edge across the final three steps. There are $8\Delta$ oriented three-step simple paths with endpoints nonadjacent, since the total number of such simple paths before testing adjacency is fixed and each four-cycle closes eight. Extend each backwards. At the first step there are $h$ choices because the three-step endpoints were nonadjacent. At a current length of $r$ vertices there are at least $k-\lfloor r/2\rfloor$ choices. Thus $\tfrac12\sum_P e(P)\ge a_r\Delta$ at each required length.

For the upper bound a missing edge may span $2s+1$ steps. Let $B$ be the biadjacency matrix of $G$ and $\lambda_i$ the eigenvalues of $BB^\top$. They belong to $[0,k^2]$, have sum $nk$, and satisfy $\sum_i\lambda_i(k^2-\lambda_i)=4\Delta$ by (3). Counting all walks, even those with repetitions, bounds the possibilities for this segment by
\[
 2nk^{2s+1}-2\sum_i\lambda_i^{s+1}
 \le 8s k^{2s-2}\Delta .
\]
Here the subtracted walks close with one edge. Each earlier backwards step costs at most $h$ choices since immediate reversals are forbidden. This proves the bound with $d_r$.

For degree five the $r=4$ term has linear coefficient $9h$ in its series factor after $z^4$ is removed. Indeed $A_4$ contributes $4h$, the actual prefix factors contribute $k+3h$ because the end edge is missing, and $g_4$ contributes $k-2$. For $r=5$ only the missing edge across the final three steps can occur, giving exactly $4h\Delta$ after division by two. This proves the replacement in (4), also consistent with \href{https://www.combinatorics.org/ojs/index.php/eljc/article/download/v5i1r11/pdf/\#page=11}{MW equation (6), p. 11}. $\square$

The implementation \texttt{shared.py} uses truncated integer series through degree 34 for the main certificates. Lemma 1 implies that the largest root of $R_G$ is at least that of $R_S$ by taking high power sums. Above the roots of $G$ we have
\[
 0\le R_G(x)\le R_S(x)\exp\left(-\Delta\sum_{j=4}^{34}\frac{\ell_j}{j x^j}\right).
 \tag{6}
\]
Also $R_G-R_S$ has top two terms
\[
 P_\Delta(x)=\Delta x^{n-5}(nk-8h-x)
 \tag{7}
\]
by the logarithmic expansion and $s_1(S)=nk$.

\section{How logarithmic certificates handle sign changes}

Let $x=by$, $0\le y\le1$, and let $t$ range over the roots of $R_G$ divided by $b$. Write $q$ for the number strictly above $y$. To bound a positive value of $R_G(x)$ there are only two possibilities.

\par\noindent\textcolor{sea}{\textbullet}\enspace If $q=0$ and $x$ is not a root, use (6). The test using $L_i$ in \S{}2 must succeed.
\par\noindent\textcolor{sea}{\textbullet}\enspace Otherwise $q$ is even and at least two. On any interval $\alpha\le y\le\beta$ an envelope consists of a polynomial $p$ and a real number $w$ such that
\[
 \begin{array}{ll}
 \exp p(t)\ge\beta-t & (0\le t\le\beta),\\
 \exp(p(t)-w)\ge t-\alpha & (\alpha\le t\le1).
 \end{array} \tag{8}
\]
Then
\[
 |R_G(by)|\le b^n\exp\left(\sum_t p(t)-qw\right).
 \tag{9}
\]

At an actual zero we can use any nonnegative bound. A negative value is bounded above by zero. In particular $x=0$ with odd $n$ needs only the bound zero. The case $x\ge b$ uses (6), with equality at a root handled separately.

We use the following exponents in order,
\[
 \mathcal J=(0,1,2,3,4,5,6,7,8,10,13,17,23,34).
\]
The coefficient list $(p_j)$ is indexed by $\mathcal J$. Put $S_j=s_j(S)$ and $H_j=n[z^j]H$. In a finite certificate let $v_j\ge0$ be zero for $j\le5$ and supplied for the other eight indices. For every $\delta=\Delta$,
\[
 \sum_t p(t)\le \sum_{j\in\mathcal J}\frac{v_j H_j+
 (p_j-v_j)(S_j+\delta\,r_j)}{b^j},
 \qquad r_j=
 \begin{cases}
 \ell_j &p_j<v_j,\\
 u_j &p_j\ge v_j .
 \end{cases}\tag{10}
\]
This follows by splitting $p_j$ into $v_j$ and $p_j-v_j$ and applying (5) with the indicated signs.

We either treat all $q\ge2$ together with $w\ge0$, or use an even cutoff $d\ge2$ and two envelopes. On $2\le q\le d$ use the endpoint maximizing $-qw$. On $q\ge d+2$ impose $w\ge0$ and take $q=d+2$ in (9). Take the maximum of these bounds and the applicable bound for $q=0$. By (6), (9) and (10) the result is a \textbf{convex} upper bound as a function of $\delta$, being a maximum of nonnegative multiples of exponentials of affine functions. All four-cycle deficits in a given interval are thus handled by two endpoint calculations after positive summation. This argument uses the \textbf{unrounded} functions. At each fixed node the set of candidate envelopes is fixed throughout the interval. Indeed the root threshold for $S$ depends only on $k,m$, and admitting a case even when no graph realizes it only enlarges the maximum. For a bounded range of $q$ the term $-qw$ is largest at the lower endpoint if $w\ge0$ and the upper endpoint otherwise. After summing with positive weights and adding the affine correction, the value at an interior deficit is bounded by the linear interpolation of the two endpoint values. Only these endpoint values are rounded outwards. No convexity of a rounded function is required.

\section{Finite comparison by positive quadrature}

At distinct nonnegative rational nodes $x_i$ use weights
\[
 \omega_i=\int_0^\infty e^{-x}\prod_{j\ne i}\frac{x-x_j}{x_i-x_j}\,dx.
\]
Each weight is computed by polynomial multiplication, synthetic division and the factorial moments. The verifier checks \textbf{strict positivity of every weight}. The formula is exact on polynomials of degree less than the number of nodes, by Lagrange interpolation.

The data file \texttt{certificate.jsonl} contains two types of finite rule. Each record has the form $[\text{tag},[k,m,a,c,\text{points}]]$, where $[a,c]$ is the interval for $\delta$. Each point specification gives an integer $z$ and an envelope entry.

\par\noindent\textcolor{sea}{\textbullet}\enspace Type \textbf{g} uses two nodes $x=b(z\pm2)/10^9$ per specification, with a common envelope on the intervening normalized interval when below $b$. There are at least $n-3$ nodes, so the rule integrates $R_G-R_S$ exactly.
\par\noindent\textcolor{sea}{\textbullet}\enspace Type \textbf{q} uses the single node $x=bz/10^5$. There are at least $n-5$ nodes. We integrate $R_G-R_S-P_\delta$, of degree at most $n-6$, and add back the integral of (7), equal to $\delta(n-5)!(nk-8h-n+4)$.

The pointwise upper bounds from \S{}4 replace $R_G$ in these sums. All $R_S$ values and the correction terms are exact. The upper bound on the difference is convex in $\delta$ because all weights are positive and the correction is affine. It therefore suffices to verify negativity with the desired margin at $a,c$. In particular there is no quadrature error to estimate. The nodes for type g were suggested by pairs near standard Laguerre quadrature nodes. Type q was suggested by linear optimization of the comparison. Neither choice requires trusting the numerical search.

Type q is used at $m=3$, $5\le k\le11$. The lower endpoints are
\[
\begin{array}{c|rrrrrrr}
 k&5&6&7&8&9&10&11\\ \hline
 a&90&100&120&145&175&195&200
\end{array}
\]
and the two intervals are $[a,2a]$ and $[2a,nkh^2/4]$. At $k=11$ we have $a=2h^2$. Below the other six cutoffs, Appendix~A proves (1) by a matching comparison and exhaustive enumeration. Type g covers every integer $2h^2\le\delta\le nkh^2/4$ for $m=3$, $12\le k\le75$, and $m=4$, $3\le k\le29$.

All polynomial and auxiliary coefficients including $w$ are stored as integers in units of $10^{-9}$. A finite envelope is a list of the fourteen $p_j$, then the eight $v_j$ and finally $w$. Its entry is $[0,\text{envelope}]$ for one piece, $[d,\text{first},\text{second}]$ for two pieces, or empty when no envelope is needed. The verifier uses the two endpoints of the interval of nodes in (8). An empty entry is allowed only above the root bound or at zero with odd $n$.

The least certified lower bounds on $k^2(1-E(G)/E(S))$ from the finite quadratures exceed $0.00356$ for $m=3$ and $0.00640$ for $m=4$. The checks use the exact baseline from (2) with $R_S=L_k^m$.

\section{A uniform bound to infinity}

This part uses a second application of (8). It is independent of finite quadrature. Let $K$ be the indicated starting degree and use the following constants.

\begin{center}\small\renewcommand{\arraystretch}{1.08}
\begin{tabular}{cccc}\toprule
{\bfseries $m$} & {\bfseries $K$} & {\bfseries $A$} & {\bfseries $B$}\\\midrule
3 & 76 & $1/100$ & $18/1000$\\
4 & 30 & $2/1000$ & $1/1000$\\\bottomrule
\end{tabular}\end{center}

For any graph including $S$, put $q_G(x)=\#\{r:R_G(r)=0,\ r>x\}$ with multiplicities. We certify for $k\ge K$,
\[
 \int_0^b e^{-x}|R_G(x)|\,dx<A E(S),\qquad
 \int_{\{0\le x\le b:\ q_G(x)\ge2\}} e^{-x}|R_G(x)|\,dx<\frac{B}{k^2}E(S).
 \tag{11}
\]
The relatively large first bound controls the normalization and first moment of a positive measure. The second, much smaller bound controls the loss in comparing the two initial integrals. In fact, at any argument where $R_G>R_S$, a positive $R_G$ must have at least two larger roots by (6). If $R_S$ is negative, it has at least $m$ larger roots since $R_S=L_k^m$. Thus (11) bounds the negative contribution of $R_S-R_G$ on the whole initial interval by $2B E(S)/k^2$.

\textbf{Derivation of the certificates for (11).} Set $\zeta=1/h$. By the van der Waerden permanent bound \href{https://www.combinatorics.org/ojs/index.php/eljc/article/download/v5i1r11/pdf/\#page=2}{MW equation (1), p. 2} and Stirling's lower bound,
\[
 E(S)\ge n!\left(\frac{m-1}{m}\right)^n
 \ge\sqrt{6n}\left(\frac{(m-1)k}{e}\right)^n.
\]
For $x=by$ in the normalized slab $y\in[\alpha,\beta]$, write $\mathbb E$ for the empirical mean over normalized roots. With $w\ge0$ from (8), $e^{-x}|R_G(x)|/E(S)$ is at most
\[
 (6n)^{-1/2}\exp\{n\Psi-q_G(x)w\},\qquad
 \Psi=\mathbb E p(t)+1+\log\frac4{m-1}-\log(1+\zeta)
                 -\frac{4y}{m(1+\zeta)}.
\]
For the $j$th normalized moment use a lower bound given by the walks of $g_0$ and an upper bound given by $H$. Explicitly, sum over Dyck paths of length $2j$, with downward steps of weight one. For an upward step at height $r$ use weights
\[
 \frac{1+(1-\lceil r/2\rceil)\zeta}{4}\quad\text{or}\quad
 \frac{1+\mathbf 1_{\{r=0\}}\zeta}{4},
\]
respectively. These are nonnegative through the lengths used. Choose the lower moment for each negative coefficient of $p$, the upper otherwise. Replace $-\log(1+\zeta)$ by $-\zeta+\zeta^2/2$ and the last term by $-4\alpha(1-\zeta)/m$. The verifier bounds the remaining logarithm from above using a rational exponential test. This gives a polynomial of degree at most 34 in $\zeta$. Its largest degree-34 Bernstein coefficient on $[0,1/(K-1)]$ supplies a simultaneous upper bound $e_I$ for the slab $I$.

Each type \textbf{h} record has the form $[k,m,\text{slabs}]$ after its tag, with $k=K$. Each slab stores the endpoints in units of $10^{-4}$ followed by a list of the fourteen $p_j$ and $w$ in units of $10^{-9}$. The verifier checks full coverage, (8), $mK e_I<-5/2$ and
\[
 \frac{4K}{\sqrt{6mK}}\sum_I |I|\exp(mK e_I)<A,\qquad
 \frac{4K^3}{\sqrt{6mK}}\sum_I |I|\exp(mK e_I-2w_I)<B.
\]
In both sums the individual terms including the prefactor decrease upon replacing $K$ by $k\ge K$, by logarithmic differentiation. Since $dx=b\,dy\le4k\,dy$, (11) follows.

\textbf{Positive tail.} We need the first-moment bound
\[
 \int_0^\infty x e^{-x}R_S(x)\,dx
 \le (3mk/2+1)E(S).
 \tag{12}
\]
We include the argument. The integral counts avoiding permutations after adjoining one unrestricted row and column by (2). Pairing them together contributes $E(S)$. Otherwise we have an old partial matching missing one row $i$ and one column $j$. If $ij$ is allowed, the total is $n E(S)$ by marking a matched edge. For a forbidden pair, write $T_{ij}$ for its partial count. In each such matching exactly $n-2k+1$ edges are outside both the block row and the block column of $ij$. Break one such edge and match its ends to $i,j$. For fixed $i,j$ the operation is injective and is reversible precisely when the two partners belong to different outside blocks. Thus $T_{ij}\le E(S)/(n-2k+1)$, sufficient for $m=4$ upon summing over the $nk$ forbidden pairs.

For $m=3$, suppose $i,j$ are in block 1. Given that $a$ rows in block 1 go to block 2, the six off-diagonal block counts alternate between $a$ and $k-a$ around the two orientations of the triangle. The number of permutations is $(k!)^6/(a!^3(k-a)!^3)$. The conditional fraction permitting reversal is $(a^2+(k-a)^2)/k^2$, by independent row and column permutations within block 1. The distribution of $a$ reweights the symmetric binomial law by $\binom ka^2$. This is decreasing in $|a-k/2|$, so its covariance under the binomial law with $(a-k/2)^2$ is nonpositive by pairing two independent copies. Hence $\operatorname{Var}(a)\le k/4$. The average fraction permitting reversal is at most $(k+1)/(2k)$. Division by $k+1$ proves $T_{ij}\le E(S)/(2k)$ and completes (12).

On $x\ge b$, $e^{-x}R_S(x)\,dx$ is a positive measure. By (11) and (12) its mass is at least $(1-A)E(S)$ and the mean of $x/k$ is at most
\[
 C_*=\frac{3m/2+1/K+4A}{1-A}.
\]
Define
\[
 D(u)=2(1-1/K)^2\sum_{j=4}^{34}\frac{\ell_j(K)}{K^{j-4}j u^j}.
\]
In this formula $\ell_j(K)$ means the lower coefficient in (4) at degree $K$. For $k\ge K$, $\ell_j(k)/k^{j-4}$ is nondecreasing. Each term in (4) after scaling is a sum of products of factors $1-c/k$ with $c\ge0$, from the backward extensions and from the tree branches. Since $2K-1>34$, the truncation does not change the path range, and the replacement at degree five is monotone as well. Using (3), the exponent subtracted in (6) is at least $D(x/k)/k^2$. Consequently $1-e^{-v}\ge v/(1+v)$, monotonicity and Jensen's inequality for the decreasing convex function $D$ yield
\[
 k^2\left(1-\frac{E(G)}{E(S)}\right)
 \ge \frac{(1-A)D(C_*)}{1+D(4-4/K)/K^2}-2B .
\]
By exact substitution this exceeds $0.045$ for $m=3$ and $0.006$ for $m=4$. Together with \S{}5 and the low-deficit lemma this proves (1) and the theorem. $\square$

\section{Reproduction and arithmetic}

From the directory \texttt{anc/}, run \texttt{small\_cases.py}, \texttt{verify.py} and \texttt{near\_blocks.py} with ordinary Python 3.11 or later, without optimization. The latter two use \texttt{shared.py}. The main verifier reads \texttt{certificate.jsonl}, which contains 14 single-node-list rules, 91 paired-node rules and 2 uniform interval records, for a total of 10,132 nodes and 340 slabs. Neither the numerical optimizer nor a floating point root computation is needed to verify the proof. The numerical summaries printed after each check are only for readability.

For completeness, the exponential tests use scale $T=10^{50}$. A lower bound on $T e^u$ starts at $T+\lfloor Tu/2^{64}\rfloor>0$ and repeats $v\mapsto\lfloor v^2/T\rfloor$ 64 times. This is valid by $1+x\le e^x$. The reciprocal at $-u$ gives an upper bound for $e^u$. Replacing $-u$ by $\min(-u,2000)$ before the lower-bound computation remains safe. Weighted sums that are rounded use upward rounding to multiples of $1/T$.

For (8) the verifier converts each of $p$ and $p-w$ on its own interval to Bernstein form. The degree-$d$ coefficients of $\sum_j a_j s^j$ on $[0,1]$ are $\sum_{j\le i}a_j\binom ij/\binom dj$. On each current subinterval take a rational tangent point $u$ and compare the affine distance to the Bernstein coefficients of
\[
 \frac{\lfloor T e^u\rfloor_{\rm lower}}{T}\,(1+P-u),
\]
where $P$ denotes the relevant polynomial. If $1+P-u<0$ the expression is nonpositive, hence below $e^P$. Otherwise the lower approximation to $e^u$ can be increased to $e^u$, and $1+P-u\le e^{P-u}$ gives the claim. If the coefficient test fails, subdivide at the midpoint by exact de Casteljau averaging and check both children. The depth guard aborts on an unproved inequality. No sampling test substitutes for a continuous bound.

\textbf{Independent arithmetic cross-check.} \texttt{crosscheck.py} reads the same data without importing the main checker or its series routines. It recomputes the envelopes by taking upper tangents to the logarithm at the midpoint distance on each subinterval. The floating point logarithm only suggests an upper value, which must pass a rational test using an odd Taylor polynomial for the exponential and repeated squaring. It also evaluates the quadrature weights via the divided difference of the entire node polynomial $P$, integrating $(P(Nx)-P(z))/(Nx-z)$ at each scaled node $z$ and dividing by $P'(z)$. Its test for the largest Laguerre zero uses all the Taylor coefficients at the argument.

For the independent moment calculation let $P_r(z)$ be the univariate alternating matching series of $K_{k-\lfloor r/2\rfloor,k-\lceil r/2\rceil}$. Vertex deletion gives $A_r=P_r/P_0$ and hence $A_r^2g_r=P_rP_{r+1}/P_0^2$. The upper series uses $[z^j]C^r=h^j r\binom{2j+r}j/(2j+r)$ by the Catalan convolution identity. For the uniform slabs the checker recovers the unscaled average moment polynomials in $h$ by Newton interpolation at $h=20,\dots,20+j$. Their degree is at most $j$ by the walk expansion in \S{}6. This cross-check covers the analytic certificates. The distinct low-deficit search remains in \texttt{near\_blocks.py}. \texttt{ryser\_leaves.py} checks the permanent at all 232 retained leaves with multiplicity. This count includes repeated isomorphism types. The script \texttt{check\_pruning.py} compares the pruning rules with an independent enumeration on four small instances.

\textbf{Additional checks on Lemma 1.} \texttt{check\_04.py} derives matching numbers by dynamic programming on the set of occupied columns, then derives power sums by Newton identities through order 34. At $n=6,k=3$ it treats all 550 row multisets, accounting for 297,200 labelled matrices. Five other parameter pairs have seven switch samples each. These tests give independent spot checks of the coefficient bounds outside the derivation of the lemma.

The SHA-256 digest of the input certificate, in two successive halves, is

\begin{flushleft}\ttfamily
9d7bcf70b754ef5e42d036dc7ae476d2\\
10529002550cfd8e6b89f2ebf5b56a3d
\end{flushleft}

\clearpage\appendix
\section{The remaining low deficits for three blocks}

Let $G$ be the forbidden graph, simple and $k$-regular with $3k$ vertices per side, $S=3K_{k,k}$, and $E(G)$ the number of permutations avoiding it. Put
\[
 \Delta=C_4(S)-C_4(G)=\tfrac14\sum_{u,v}c_{uv}(k-c_{uv}),
\]
where $c_{uv}$ counts common neighbors of rows $u,v$ and the sum is ordered. Indeed $\sum_v c_{uv}=k^2$ and $4C_4(G)=\sum_{u\ne v}c_{uv}(c_{uv}-1)$. Equality $\Delta=0$ forces identical or disjoint row neighborhoods, i.e. the block pattern.

\textbf{Lemma.} For the following cases with $1\le\Delta\le D_k$,
\[
 E(S)-E(G)> E(S)/(300k^2).
\]

\begin{center}\small\renewcommand{\arraystretch}{1.08}
\begin{tabular}{cccc}\toprule
{\bfseries $k$} & {\bfseries $D_k$} & {\bfseries Leaves after removing one block} & {\bfseries Leaves with no block}\\\midrule
5 & 89 & analytic & 218\\
6 & 99 & analytic & 8\\
7 & 119 & 1 & 2\\
8 & 144 & 1 & 0\\
9 & 174 & 1 & 0\\
10 & 194 & 1 & 0\\\bottomrule
\end{tabular}\end{center}

Here a block means a component $K_{k,k}$. Two such blocks force three. Each leaf is a verified matrix. Repeated isomorphism types are allowed, so no graph is discarded on the basis of a numerical fingerprint. All integer operations are in \texttt{near\_blocks.py}.

\subsection*{A block at $k=5,6$}

If a block is present, its $k$ rows must map to columns outside the block, and its $k$ columns receive rows from outside. Thus
\[
 E(G)=(k!)^2 M_k(H)
\]
where $H$ is the bipartite complement of the remaining graph in its $2k$ by $2k$ square, and $M_i$ counts $i$-edge matchings. Each pairwise intersection size in that square is unchanged on complementation, since $2k-(2k-c)=c$. Thus the deficit of $H$ from $T=2K_{k,k}$ is also $\Delta$.

Write $s_j$ for sums of $j$th powers of the nonnegative roots of the monic rook polynomial $R$. Since $\sum_i M_i z^i=\prod_r(1+r z)$ over these roots, the logarithm of the quotient of the matching generating functions for $T$ and $H$ is
\[
 \sum_{j\ge4}(-1)^j(s_j(H)-s_j(T))z^j/j.
\]
Only the linear term of its exponential matters through degree seven. Equivalently multiply the series by the generating function for $T$ and use $1-e^{-y}=y+O(y^2)$. Thus for $k=5,6$ the difference per unit deficit is
\[
 \frac{M_k(T)-M_k(H)}{\Delta}
 =\sum_{j=4}^k\frac{(-1)^j M_{k-j}(T)}{j}
       \frac{s_j(H)-s_j(T)}{\Delta}.
\]
The fourth and fifth normalized differences are $4$ and $40(k-1)$, respectively. At $k=6$ use also the lower bound on the sixth normalized difference from the path-tree expansion in Lemma 1, computed by \texttt{shared.py}. This gives $18$ at $k=5$ and at least $1042/3$ at $k=6$. The implementation calculates $M_i(T)$ from the power sums by Newton's identities. By the independent combinatorial bound $\Delta\ge2(k-1)^2$ in equation~(3) in Section~2, both bounds already imply the asserted strict inequality.

\subsection*{Enumeration without a block}

Remove one block if present, which does not change the deficit. Let $n=2k$ or $3k$ be the remaining size per side. Group identical rows into types of multiplicities $t_1\ge\cdots\ge t_m$. No multiplicity reaches $k$, since its columns would then form a block. Each type $i$ has support $A_i$ of size $k$. For distinct types set $c_{ij}=|A_i\cap A_j|\le q=k-1$. The residual intersection sum for one row of type $i$ before any other type is inspected equals $k(k-t_i)$. Hence
\[
 4\Delta=\sum_i t_i k(k-t_i)+
 2\sum_{i<j} t_i t_j c_{ij}(q-c_{ij}). \tag{A.1}
\]
For nonnegative integers $a_\nu\le L\le q$ summing to $r$, the minimum of $\sum_\nu a_\nu(q-a_\nu)$ is
\[
 H_L(r)=r(q-L)+w(L-w),\qquad w=r\bmod L.
\]
This follows by transferring units toward the larger of two nonextreme values until at most one entry is interior. For $L=0$ require $r=0$ with cost zero. Applying this to all other rows for a given type, with repeats, gives the initial bound per row
\[
 k(k-t_i)+H_q(k(k-t_i))=(k-t_i)(k+t_i-1).
\]
This bound is nonincreasing in the multiplicity. It justifies the early stopping in the generation of all integer partitions of $n$ into parts at most $q$.

\textbf{Canonical choices.} Among types of equal size, greedily take a remaining type with lexicographically largest intersection vector with already selected types, with arbitrary tie breaking. Two successive equal-size types must therefore have nonincreasing vectors when restricted to the prefix preceding both. Columns with identical membership in the chosen types are interchangeable. Split each such cell into an initial segment in the new support and the rest. This represents every matrix after some column permutation. In each new cell, the still needed column degree must be a subset sum of remaining type sizes. This is a necessary test only. Distinct supports cannot coincide and intersecting types must have combined multiplicity at most $k$.

\textbf{Pruning by the remaining budget.} Subtract the first sum in (A.1) and the known pairs of the second sum from $4D_k$, leaving a budget $s$. For each selected type compute the sum $r_i$ of its still unknown intersections with individual future rows by subtracting the known intersections from $k(k-t_i)$. If there are $b$ future rows and $L_i$ bounds each such intersection, require $0\le r_i\le bL_i$. Start with $L_i=q$.

One optional tightening is important for speed. If all future types have the same multiplicity as the most recently selected type, then their intersection vectors with the preceding types are lexicographically bounded by the last chosen vector. In its first coordinate $a$ the cap is $a$. If the remaining sum equals $ba$, all these future coordinates must be $a$, so the cap applies in the next coordinate as well. Continue until the first strict inequality. This argument places no extra restriction on intersection with the most recently selected type.

Let $U=\sum_{\rm selected}t_i H_{L_i}(r_i)$ and $V=\sum_{\rm future}t_i H_q(k(k-t_i))$. Counting unknown interactions once from each endpoint gives $s\ge U+V$. Counting only selected-to-future pairs in both directions gives $s\ge 2U$. The code tests both inequalities. All eliminations thus preserve at least one representative of every feasible matrix.

\clearpage
\subsection*{Counting the extensions}

At each leaf recheck row sizes, column sizes, distinctness and the original ordered deficit formula. Restore any removed block. Assign allowed columns one by one. At a state with $r_i$ unused rows of type $i$, the number of choices of this type for an allowed column is $r_i$. Decrement it, recurse and sum the weighted values. The empty assignment of remaining columns has one completion. Memoization in $(r_i)$ computes the exact permanent. The block answer is
\[
 E(S)=(k!)^3\sum_{a=0}^k\binom ka^3,
\]
since each block of rows sends $a$ rows to the next block cyclically and $k-a$ to the other one. This formula is checked independently by the same recurrence. The program prints the exact maximum and minimum relative loss for each nonempty branch. It verifies the factor $300k^2$ at every leaf and in the two analytic branches.

\section*{Reproducing the computations}
Extract the source archive and change to \texttt{anc/}. Use Python 3.11 or later with assertions enabled. The following commands use only the standard library. Keep \texttt{shared.py} and \texttt{certificate.jsonl} in this directory. The scripts may be run in any order.

\begin{center}\small\renewcommand{\arraystretch}{1.28}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Command} & \textbf{What to check}\\\midrule
\texttt{python small\_cases.py} & Both exceptional pairs, the seven cycle profiles at $(4,2)$ and the block count at $(3,4)$.\\
\texttt{python verify.py} & The 105 finite rules with 10,132 nodes and both uniform bounds with 340 slabs in total.\\
\texttt{python near\_blocks.py} & The analytic and enumerated branches in Appendix~A for $5\le k\le10$.\\
\texttt{python crosscheck.py} & A second evaluation of the analytic certificates, independent of the main verifier.\\
\texttt{python check\_pruning.py} & A test of the pruning rules on four small instances.\\
\texttt{python ryser\_leaves.py} & Agreement with the permanent evaluated by Ryser's formula on all 232 retained leaves, with repetitions.\\
\texttt{python check\_04.py} & Power sums through degree 34 on 550 row multisets and 35 additional samples.\\
\bottomrule
\end{tabularx}\end{center}

The two analytic checks read the same certificate. They verify the inequalities used in Sections~5 and~6. The separate leaf check uses the generator of Appendix~A, so it tests the permanent calculation but does not independently establish completeness of the enumeration.

\section*{References}
\refentry{[MW]}{B. D. McKay and I. M. Wanless. \href{https://www.combinatorics.org/ojs/index.php/eljc/article/view/v5i1r11}{Maximising the permanent of (0,1)-matrices and the number of extensions of Latin rectangles}. \emph{Electronic Journal of Combinatorics} 5 (1998), R11.}
\refentry{[WZ]}{J. Wang and Q. Zhu. \href{https://hexagonmath.org/2611.01332v1}{The permanent of the complement of the projective plane of order three is minimal}. Hexagon 2611.01332v1 (2026).}
\end{document}